\documentclass[11pt,a4paper]{article}
\usepackage[left=24mm,right=24mm,top=23mm,bottom=22mm,headheight=14pt]{geometry}

\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\definecolor{ink}{HTML}{14314E}
\definecolor{link}{HTML}{006862}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,pdfauthor={Daniel Cahill},pdftitle={Summable motions above exponent two in periodic Maxwell frameworks}]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ii}{\mathrm i}
\title{\color{ink}\bfseries Summable motions above exponent two\\in periodic Maxwell frameworks}
\author{Daniel Cahill}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For each $q>2$ we construct a connected periodic bar-joint framework with a nonzero real $\ell^q$ infinitesimal motion and no nonzero $\ell^2$ infinitesimal motion. The example has two vertex orbits and satisfies the Maxwell count. Its rigidity symbol has a smooth hypersurface of singular phases with definite second fundamental form. Superposition over a small patch yields one motion in every $\ell^q$ with $q>2d/(d-1)$ in dimension $d$. Varying $d$ answers the unrestricted-dimensional question of Acuaviva, Esson, Kastis and Schulze.
\end{abstract}

\section{Statement and construction}
An infinitesimal motion $u$ assigns a vector to each joint of a framework with placement $p$, subject to
\[
  (p(v)-p(w))\cdot(u(v)-u(w))=0
\]
on every bar $vw$. We extend the dot product bilinearly to complex velocities.
The rigid unit mode (RUM) spectrum consists of the characters of the translation lattice admitting a nonzero phase-periodic motion. Such a motion transforms by the character under each translation.

For periodic Maxwell frameworks, \cite[Theorem 2.2]{rum} equates a full RUM torus with the existence of a nonzero finitely supported, summable or square-summable motion. Their Theorem 4.9 treats motions vanishing at infinity by integrating along a planar curve. Their last section asks about $\ell^q$ for $q>2$. The operator and symbol viewpoint goes back to work including \cite{op}.

\begin{theorem}
For every integer $d\ge2$ there is a connected, simple, locally finite framework spanning $\R^d$ with standard periods, two joint orbits and $2d$ bar orbits, with a proper RUM spectrum and no nonzero square-summable infinitesimal motion. It admits a single nonzero real infinitesimal motion belonging to $\ell^q$ for every $q>2d/(d-1)$.
\end{theorem}
For any proposed exponent $q>2$, choose an integer $d>q/(q-2)$. The theorem then disproves the proposed equivalence for this exponent. The argument leaves the endpoint and any sharper fixed-dimensional thresholds open.

Write $m=d-1$ and put
\[
 a=((d+1)(d-\tfrac12))^{-1/2},\qquad b=a(1,\ldots,1).
\]
Since $a^{-2}=d^2+(d-1)/2$, we have $0<a<1/d$. Label joints $X_k$ at $k$ and $Y_k$ at $k+b$ for $k\in\Z^d$. Join $X_k$ to every $Y_{k+\sigma e_i}$ for $\sigma=\pm1$ and $1\le i\le d$. Use only the component with even coordinate sum for $X$ and odd for $Y$.

\newpage
Let $L$ be the even-sum lattice. Two-bar walks between $X$ joints yield translations by
\[
 2e_1,\ e_2-e_1,\ldots,e_d-e_1
\]
and their negatives. These form a basis of $L$, since the coordinates of $k\in L$ in this basis are $(\sum_i k_i/2,k_2,\ldots,k_d)$. Every odd $Y$ has a neighbour in the component. This proves connectivity. There are no loops or multiple edges, and each joint has degree $2d$. The two position cosets are disjoint, uniformly discrete and together span $\R^d$. An interior point of a bar has some coordinate $j\ne i$ strictly between $k_j$ and $k_j+a$, so cannot be a third joint. Representatives $X_0,Y_{e_1}$ give exactly $2d$ distinct gains $\sigma e_i-e_1\in L$. This is the Maxwell count.

Let $T$ send the displayed lattice basis to the standard basis. With positions $Tp$ and velocities $T^{-\mathsf T}u$ the bar equations are unchanged. This invertible change preserves all $\ell^q$ membership by equivalence of finite-dimensional norms and relabels the characters. We may calculate in the original coordinates.

\section{The rigidity symbol}
Set $z_i=e^{\ii\theta_i}$. For a phase with velocities $Ue^{\ii k\cdot\theta}$ and $Ve^{\ii k\cdot\theta}$ on $X_k$ and $Y_k$, the equations are
\begin{equation}\label{symbol}
 (b+\sigma e_i)\cdot U=z_i^\sigma(b+\sigma e_i)\cdot V
 \qquad(1\le i\le d,\ \sigma=\pm1).
\end{equation}
For the component, a restricted character on $L$ gives precisely this system, with $Y$ representative velocity $z_1 V$. In particular no restriction is imposed on the two representative velocities by this notation.

On $0<\theta_i<\pi$ write $s_i=\sin\theta_i$, $c_i=\cos\theta_i$, $A=b\cdot U$, $B=b\cdot V$ and
\[
 H=\sum_i\frac{a c_i}{\ii s_i},\qquad J=\sum_i\frac{a}{\ii s_i}.
\]
Adding and subtracting the two signs gives $A=c_i B+\ii s_iV_i$ and $U_i=\ii s_iB+c_iV_i$. Hence
\begin{equation}\label{lift}
 V_i=\frac{A-c_iB}{\ii s_i},\qquad U_i=\frac{c_i A-B}{\ii s_i},\qquad
 \begin{pmatrix}1-H&J\\-J&1+H\end{pmatrix}\binom AB=0.
\end{equation}
Conversely the matrix equation restores the two scalar projections, so these formulas give precisely the kernel of \eqref{symbol}. For $x_i=\tan(\theta_i/2)$ put $P=\sum_i x_i$, $Q=\sum_i x_i^{-1}$. The determinant in \eqref{lift} is
\[
 1-H^2+J^2=1-a^2PQ
\]
by the half-angle identities for $\csc\theta_i\pm\cot\theta_i$. When all angles are $\pi/2$ this is $1-a^2d^2>0$. Thus the component excludes the character $(-1,1,\ldots,1)$ in its standard basis.

To exclude square-summable motions, extend by zero on the other parity component. Apply the Fourier series isometry on $\Z^d$ to each of the $2d$ scalar sequences. Translation by a signed unit vector becomes multiplication by the corresponding monomial, so \eqref{symbol} holds almost everywhere for the transformed velocities. Equations \eqref{lift} apply whenever all sines are nonzero, a set of full measure.

Fix all angles except the first and let $H_0,J_0$ omit the first summand. Write $D=1-H_0^2+J_0^2-a^2$. Multiplying the determinant by $2z_1\ii s_1$ gives
\[
 (D-2aH_0)z_1^2+4aJ_0z_1-D-2aH_0.
\]
Identically zero would force $H_0=J_0=D=0$, contradicting $a^2<1$. Each such slice has at most two roots. Fubini gives invertibility almost everywhere, and the Fourier isometry forces the motion to vanish. This also excludes nonzero finitely supported and $\ell^1$ motions.
\newpage
\section{A definite graph and a real motion}
At $x=(2,1,\ldots,1)$ the function $F=a^2PQ-1$ vanishes. Use angular increments $(h(w),w)$ from $\theta_*=(2\arctan 2,\pi/2,\ldots,\pi/2)$, where $w\in\R^m$. To solve $F=0$, write $p,q_0$ for the sums $P,Q$ omitting the first term, and $M=a^{-2}-pq_0-1$. Then
\[
 x_1=\frac{M+\sqrt{M^2-4pq_0}}{2q_0},\qquad
 h(w)=2(\arctan x_1-\arctan 2).
\]
Indeed $q_0x_1^2-Mx_1+p=0$. At zero the roots are $2$ and $1/2$, so this is smooth on a neighbourhood where all half-angle tangents are positive.

For a direction $(e,v)$ put $s=\sum v_j$ and $t=\sum v_j^2$. Along the angular line in this direction the first two derivatives of $P$ at the centre are $s+5e/2,t+5e^2$, and those of $Q$ are $-s-5e/8,t+5e^2/16$. Thus
\[
 a^{-2}DF[e,v]=15me/8-3s/2.
\]
For a tangent direction, substitution of $s=5me/4$ into the product rule gives
\[
 a^{-2}D^2F[(e,v),(e,v)]=(2m+5/2)(t-25me^2/16)+45me^2/32.
\]
Positivity for nonzero tangent directions follows from $s^2\le mt$. Differentiating $F(\theta_*+(h(w),w))=0$ twice and using $F_1=15ma^2/8>0$ shows $D^2h(0)$ is negative definite. By compactness of the unit sphere, choose $R,c>0$ so the graph is smooth and
\begin{equation}\label{hess}
 D^2h(w)[u,u]\le-c\quad (\|w\|_\infty<4R,\ \|u\|_\infty=1).
\end{equation}

Set $(A,B)=(J,H-1)$, which solves \eqref{lift} since the determinant vanishes. The recovered $U,V$ depend smoothly on $w$. Choose $0<r\le R$ sufficiently small. Put $\chi(w)=\exp(-1/(r^2-|w|_2^2))$ for $|w|_2<r$ and zero otherwise. For the appropriate labels of each type set
\[
 (u_X(k),u_Y(k))=\operatorname{Re}\int_{\R^m}
 \chi(w)\ii(U,V)\exp\big(\ii k\cdot(\theta_*+(h(w),w))\big)\,dw .
\]
Here the integrand is extended by zero off the patch. The bar equations follow by linearity, and $b\cdot u_X(0)=\int\chi\sum_i a/\sin\theta_i\,dw>0$. Transport the velocities as on page 2. Each resulting component is the real part of an integral with a fixed smooth amplitude supported in $\|w\|_\infty\le R$.
\newpage
\section{Uniform decay by differencing}
Write $k=(l,k')$ and drop a constant phase of modulus one. For each of the finitely many amplitudes $f$ we bound
\[
 I(k)=\int f(w)e^{\ii\phi(w)}\,dw,\qquad \phi(w)=k'\cdot w+l h(w).
\]
We use the following uniform integration by parts observation. Suppose $D_u g=\ii\lambda Dg$ for a unit-modulus function $g$, with $D$ a smooth nonvanishing scalar near a fixed compact support. Then
\[
 \ii\lambda\int f g=-\int D_u(f/D)g .
\]
The quotient is extended by zero away from the support. Iteration bounds $|\lambda|^N|\int fg|$ uniformly if the direction, amplitude and divisor vary smoothly over compact parameters and $D$ stays away from zero there. Indeed the differentiated amplitudes have the same support bound and each is bounded there by compactness. Smoothness of $g$ is needed only near the support.

For $l\ne0$, Fubini and the measure-preserving shear give
\[
 |I(k)|^2=\int C(z)\,dz,\quad
 C(z)=\int f(w+z)\overline{f(w)}e^{\ii(\phi(w+z)-\phi(w))}\,dw .
\]
The original product is absolutely integrable. Write $z=\rho u$, $\rho=\|z\|_\infty$. Only $0<\rho\le 2R$ matters apart from the origin. The directional derivative of the phase difference along $u$ equals $l\rho$ times
\[
 D(w,u,\rho)=\int_0^1 D^2h(w+t\rho u)[u,u]\,dt .
\]
All arguments lie in the ball of radius $3R$ on the fixed support $\|w\|_\infty\le R$. Differentiation under the integral gives joint smoothness even at $\rho=0$, and \eqref{hess} gives $D\le-c$. Apply the observation with orders zero and $N=m+1$. Combining the bounds gives
\[
 |C(z)|\le C_N(1+|l|\|z\|_\infty)^{-N}
 \quad\text{almost everywhere}.
\]
Integration and scaling by $|l|$ give $|I(k)|^2\le C'|l|^{-m}$ because $N>m$.

For $k\ne0$, if $|l|>\delta\|k'\|_\infty$ this suffices. Otherwise take $|k'_j|=\|k'\|_\infty>0$. The divisor $1+(l/k'_j)\partial_j h$ is at least $1/2$ for a fixed sufficiently small $\delta>0$. Using direction $e_j$ and $\lambda=k'_j$ gives $|I(k)|\le C|k'_j|^{-m}$. Including the trivial bound at zero gives $|I(k)|\le C(1+\|k\|_\infty)^{-m/2}$.
\newpage
\section{Summability and scope}
Both joint types therefore obey the same bound in the original integer labels. For $p=mq/2>d$ we have
\[
 \sum_{k\in\Z^d}(1+\|k\|_\infty)^{-p}
 \le \left(\sum_{n\in\Z}(1+|n|)^{-p/d}\right)^d<\infty.
\]
Restriction to the parity classes preserves convergence. This proves the theorem, with a single choice of amplitude for the entire indicated range.\qed

In dimension two this gives every $q>4$, and in dimension three every $q>3$. The answer for exponents arbitrarily close to two uses increasing dimension. The construction gives no conclusion at the threshold $2d/(d-1)$.

\subsection*{Correspondence with the formal proof}
The accompanying Lean project uses $m=d-1$ and indexes the distinguished coordinate by \texttt{none}. The graph is written directly in standard cells. The two addresses in cell $n$ are $T^{-1}n$ and $T^{-1}n+e_1$. The formal norm on vectors is the maximum norm, equivalent to the Euclidean norm for each fixed $d$.

\begin{itemize}
\item \texttt{Motion.no\_square} excludes nonzero complex motions in $\ell^2$.\par \texttt{Motion.missing\_character} excludes the quarter-turn phase restricted to the period lattice.
\item \texttt{Motion.normal\_sq} and \texttt{Motion.complementary} establish the two bounds of Section 4. The proof uses the larger ball in \eqref{hess} to control every segment. It requires no general stationary phase theorem.
\item \texttt{Motion.fixed\_dimension} proves simultaneous summability. \texttt{Motion.answer} chooses the dimension for each $q>2$ and combines the real motion, complex exclusion and missing character.
\end{itemize}

Daniel Cahill directed the research. OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used for mathematical discovery, proof development, Lean formalization, verification and manuscript writing. The principal formal statements are checked by Lean; the human-readable manuscript contains the additional geometric observations identified above. Independent human peer review remains outstanding.

\end{document}